\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Inc}{\operatorname{Inc}}
\newcommand{\ltp}{<_{P}}
\newcommand{\nlp}{\not<_{P}}
\newcommand{\sur}{\operatorname{sur}}

\newcommand{\D}{\mathcal D}
\title{Vertex labels and the Schur correspondence:\\
a counting obstruction, a corrected selector, and inverse maps}
\author{Zackary Loevseth}
\date{26 December 2026}

\begin{document}
\maketitle

\begin{abstract}
For a claw-free graph \(G\), Bayer, Castellano and Celano
give a tunnel-hook description of the Schur coefficient
\([s_{(a,b,1^k)}]X_G\) in arXiv:2612.27462v1.
We exhibit a labeled incomparability graph of a \((3+1)\)-free poset
for which their stated count at shape \((2,2,1,1)\) is \(21\), whereas
the coefficient and the number of \(P\)-tableaux are both \(20\).
The discrepancy extends to every \(a\ge b\ge2\), \(k\ge2\).
We repair the counting rule for those shapes by allowing all sources
in the residual acyclic orientation to compete in the final selection,
rather than the consecutive independent prefix.
A direct sign-reversing argument proves the resulting formula;
the original and corrected counts agree for \(k\le1\).
For a poset labeled by a linear extension, the original and corrected
selectors agree for every \(k\).
In that labeling we give mutually inverse maps between \(P\)-tableaux
and the stated coverings, each requiring at most one exchange followed
by canonical reordering, in \(O(n^3)\) time and \(O(n^2)\) space.
The counting repair does not assert a bijection to the corrected target
at fixed non-order-compatible labels.
\end{abstract}

\section{Introduction}

Let \(X_G\) denote the chromatic symmetric function of a finite simple
graph. For a \((3+1)\)-free poset \(P\), Gasharov's Schur expansion
\cite{gasharov} interprets the coefficient of \(s_\lambda\) in
\(X_{\Inc(P)}\) as a number of \(P\)-tableaux.
Bayer, Castellano and Celano \cite{bcc} give a positive interpretation
of the Schur coefficients of a claw-free graph at shapes
\((a,b,1^k)\) using tunnel hook coverings. Their Theorem~1.1, repeated
as Theorem~6.19, states a counting identity for labeled claw-free graphs;
their Problem~7.1 asks for a corresponding bijection in the poset case.
We work with the precise definitions in version~1 of their preprint.
In particular, its Section~2.2 allows positive-integer vertex labels,
and imposes no linear-extension requirement.

We consider \(a\ge b\ge2\) and \(k\ge0\) throughout, with \(n=a+b+k\).
The three contributions are a concrete obstruction under a prescribed
numeric labeling, a corrected counting rule using a broader candidate
set, and an explicit one-exchange correspondence under natural
labels. The latter supplies an answer to Problem~7.1 when the solver
may first label an abstract poset by any linear extension; it cannot
supply a bijection between fixed prescribed sets of unequal size.
If the labeling is already fixed and not order-compatible, the
corrected count alone does not give the asserted constructive map.

\section{Definitions and statements}

Take \(V(G)=[n]\), with arbitrary distinct numeric labels ordered as
usual. Any finite set of distinct positive-integer labels may be
replaced order-preservingly by \([n]\).
At the identity tunnel-hook permutation, hooks are precisely their rows
\cite[Remark~2.7 and Definitions~4.1, 4.3]{bcc}.
A filling of shape \(\lambda=(a,b,1^k)\) uses every label once. Let
\(A,B\) be the first and second row sets, respectively. Its tunnel word
\(\pi\) reads those rows right to left, in top-down order, followed by
the tail of \(k\) singletons in top-down order.
In keeping with \cite[Definition~3.1]{bcc}, give position \(i\) rank
\[
 r_i=1+\max\bigl(\{r_j:j<i,\ \pi_j\pi_i\in E(G)\}\cup\{0\}\bigr).
\]
This is the maximum number of vertices in a subsequence ending at
\(i\) with every consecutive pair adjacent in \(G\).
A CG-descent is a strict lexicographic decrease of
\((r_i,\pi_i)\) at adjacent positions.

A printed covering is an identity filling satisfying the following
tests, which are precisely the specialization of
\cite[Theorem~1.1]{bcc} to the shape considered.
\begin{enumerate}
\item Within each of the first two row blocks, the keys
\((r_i,\pi_i)\) strictly decrease in tunnel order.
\item Among the connected components of the induced graph
\(G[A\cup B]\), list only the odd-order paths, including isolated
vertices, in order of the smaller numeric endpoint. Ignore even-order
paths and cycles. Record \(1\) for endpoints in \(A\) or \(2\)
for endpoints in \(B\). Every prefix of the resulting word has
at least as many \(1\)'s as \(2\)'s (the \(\sigma\)-lattice test in
\cite[Definitions~6.1--6.3]{bcc}); the empty word is allowed.
\item The singleton tail is strictly increasing in the rank-label key,
so there is no CG-descent starting below the second hook.
\item Let \(U_0\) be \(B\) together with the longest consecutive
initial segment of the singleton tail having independent union with
\(B\). For each \(v\in U_0\), consider its component in
\(H_v=G[A\cup B\cup\{v\}]\).
Give priority I if \(v\) is the smaller endpoint of an odd-order path
(an isolate is its own endpoint), priority II if it is an endpoint of
an even-order path, and priority III otherwise.
The winner minimizes (priority, numeric label). Require it to lie
in \(B\) \cite[Definition~6.13]{bcc}.
\end{enumerate}
A decreasing block is independent, since any edge within it points
from an earlier to a later vertex of strictly higher rank.
Thus \(A,B\) are independent and their induced bipartite graph has
maximum degree at most two by claw-freeness; its components are paths
and even cycles. The same holds for \(G[A\cup U_0]\).

For the corrected test replace \(U_0\) by the full set \(U\) of
vertices after the first row that have no earlier neighbor after the
first row. Equivalently, direct all edges after \(A\) from earlier
to later positions; \(U\) is the entire source set of the resulting
acyclic orientation on \(V(G)\setminus A\).
The set \(U\) is independent, \(B\subseteq U_0\subseteq U\), and the
candidate graph remains \(H_v=G[A\cup B\cup\{v\}]\), not
\(G[A\cup U]\). Denote the full selector by \(s(A,B,U)\).

\begin{theorem}[Obstruction]\label{thm:obstruction}
There exists a prescribed labeling of a \((3+1)\)-free poset \(P\)
with \(G=\Inc(P)\) on six vertices such that the shape \((2,2,1,1)\)
has \(20\) \(P\)-tableaux and \(21\) printed coverings, and
\([s_{(2,2,1,1)}]X_G=20\).
For every \(a\ge b\ge2,\ k\ge2\), some prescribed labeling of a
\((3+1)\)-free poset gives strictly more printed coverings than
\(P\)-tableaux of shape \((a,b,1^k)\).
\end{theorem}

\begin{theorem}[Corrected counting rule]\label{thm:count}
For every labeled claw-free graph and shape \((a,b,1^k)\) in the
stated range, the number of identity fillings satisfying the first
three tests and \(s(A,B,U)\in B\) equals
\([s_{(a,b,1^k)}]X_G\). The printed count is at least this coefficient,
and the two rules agree when \(k\le1\).
\end{theorem}

A \(P\)-tableau uses each element once, has rows strictly increasing
in \(P\), and satisfies that a lower entry is not strictly smaller in
\(P\) than the entry immediately above it
\cite{gasharov,sw}. A labeling is natural, or a linear-extension
labeling, if \(x\ltp y\) implies \(x<y\) numerically.
No unit-interval hypothesis is required.

\begin{theorem}[Constructive natural-label correspondence]\label{thm:map}
For every finite \((3+1)\)-free poset with a linear-extension labeling,
and every shape \((a,b,1^k)\) in the stated range, the printed and
corrected selectors agree on the fillings satisfying the other tests.
There are mutually inverse maps between \(P\)-tableaux and printed
coverings, using at most one exchange between the second row and the
tail, followed by reordering. Given adjacency and order matrices, the
maps take \(O(n^3)\) time and \(O(n^2)\) space.
\end{theorem}

\section{The six-vertex obstruction}\label{sec:witness}

Form the ordinal sum
\[
 (\{2,5,6\},\,2\ltp6)\ \oplus\ \{3\}\
 \oplus\ (\{1,4\},\,\text{antichain}),
\]
where the first block has only the displayed strict internal
relation, and every earlier block lies below every later block.
The incomparability graph \(G\) has exactly the edges \(25,56,14\)
(as unordered pairs), and is a disjoint union of a three-vertex path,
an edge and an isolate. It is claw-free, so the poset is
\((3+1)\)-free: any induced \((3+1)\) would give an induced claw.
This prescribed labeling is not natural. Indeed nonedges \(12,24\)
and the edge \(14\) prevent these labels from being compatible with
any linear-extension ordering on the graph.

At shape \((2,2,1,1)\), record each filling by its six entries in row-major
order. Thus the tunnel word of \(ab/cd/x/y\) is \(badcxy\).
Table~\ref{tab:witness} gives both complete sets, grouped by the
unordered first row.

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}cll@{}}
\toprule
\(A\)& \(P\)-tableaux & Printed coverings \\
\midrule
12 & 215463 216453 & 123456 123465 123546 123645 \\
13 & --- & 132645 135426 136452 \\
15 & 512463 & 152634 153246 \\
16 & 615423 & 163542 \\
23 & 235164 235461 236154 236451 & 234516 234615 \\
24 & 245163 246153 & 243156 243165 243615 \\
26 & 265134 265314 265341 265431 & 263541 \\
34 & --- & 345126 346152 \\
35 & 532164 532461 & 354216 354612 \\
36 & 635124 635421 & 364512 \\
45 & 542163 & --- \\
46 & 645123 & --- \\
\midrule
Total & 20 & 21 \\
\bottomrule
\end{tabular}
\caption{The two prescribed sets, with decimal strings representing
distinct row-major fillings. A dash indicates an empty set.}
\label{tab:witness}
\end{table}

One reproducible enumeration is to loop over all \(6!\) permutations
and test the two row inequalities and four vertical comparisons for
the tableaux separately from the covering predicate. Successive
covering filters leave
\[
 720\xrightarrow{\text{within-row}}116
 \xrightarrow{\text{ballot}}62
 \xrightarrow{\text{tail}}36
 \xrightarrow{\text{selector}}21.
\]
An alternative enumeration starts from all ordered disjoint
independent pairs \(A,B\); the order in \(A\) is forced by the
rank-label keys (all ranks in \(A\) are one), and the corresponding
ranks in \(B\) are one plus the indicator of a neighbor in \(A\).
Try the two remaining tail orders, compute their ranks by the
recurrence, and apply the last three tests. In each enumeration
tableaux are checked independently using the poset relation.

The coefficient can also be evaluated without the tableau
interpretation or the proposed rule. Inclusion-exclusion on the
edges of the three-vertex path gives
\(X_{P_3}=p_1^3-2p_1p_2+p_3=e_1e_2+3e_3\).
Since \(X_{K_2}=2e_2\) and \(X_{K_1}=e_1\), multiplicativity gives
\[
 X_G=2e_1^2e_2^2+6e_1e_2e_3.
\]
Apply \(\omega:e_i\mapsto h_i\), which conjugates Schur shapes.
For shape \((4,2)\), in variables \(1,z\), the functional
\([z^2]-[z]\) extracts the relevant coefficient:
\(s_{(6-j,j)}(1,z)\) has one term at each degree
\(j,\ldots,6-j\), and longer shapes vanish.
Consequently
\begin{align*}
 [s_{(2,2,1,1)}]X_G&=
 2([z^2]-[z])(1+z)^2(1+z+z^2)^2\\
 &\quad+6([z^2]-[z])(1+z)(1+z+z^2)(1+z+z^2+z^3)\\
 &=2(8-4)+6(5-3)=20.
\end{align*}
This disproves the stated counting identity of
\cite[Theorems~1.1, 6.19]{bcc} for the admitted prescribed labels.

The filling \(35/46/1/2\) has word \(536412\), ranks \(112122\),
and odd-path word \(12\), arising from isolates \(3,4\).
Its within-row steps descend and its tail step ascends.
Edge \(14\) stops the independent prefix at \(B=\{4,6\}\);
vertex \(4\) wins the printed selection.
But the later label \(2\) has no earlier neighbor after \(A\)
and is the smaller endpoint of \(2\)--\(5\)--\(6\) in its own
candidate graph. It beats \(4\) in the full selector and lies outside
\(B\).

There is a separate diagnostic for the proof of the printed involution.
Take hook sizes \((2,3,0,1)\) and permutation \((1,3,2,4)\).
The first hook has \(A=\{3,5\}\), the second \(B=\{2,4,6\}\),
and the final singleton is \(1\); the second hook takes its row and
the next singleton, leaving hook three empty.
Word \(53\,|\,624\,|\,\varnothing\,|\,1\) has ranks \(112212\).
Odd-path word \(212\) passes with buffer one; there is no comparison
in the tail. Vertex \(2\) wins the printed selection in \(B\), giving
the case \(C_2\) of \cite[Definition~6.14]{bcc}.
The prescribed deletion leaves \(53\,|\,64\,|\,2\,|\,1\) with
ranks \(112122\); the step from \(2\) to \(1\) is a CG-descent.
Thus the output violates the no-tail-descent constraint despite
preserving ranks at vertices. This identifies the specific
cross-boundary issue with the proposed toggle in
\cite[p.~25, Theorem~6.18]{bcc}.
The unequal cardinalities prove the stronger obstruction regardless
of the chosen bijection.

\section{A signed configuration formula}

We now prove Theorem~\ref{thm:count} from the Hall inner product
and a sign-reversing involution.
Write \(\lambda=(a,b,1^k)\), and use the convention \(h_0=e_0=1\).
Laplace expansion of Jacobi--Trudi along the first two rows gives
\begin{equation}\label{eq:jt}
 s_\lambda=\sum_{t=0}^k(-1)^t
 \bigl(h_a h_{b+t}-h_{b-1}h_{a+t+1}\bigr)e_{k-t}.
\end{equation}
Indeed one selected column must be the first, because the other
entries of the first column are zero. For columns \(1,t+2\)
the complementary minor has a unit upper-triangular leading block
of size \(t\), a zero block below it and the Jacobi--Trudi matrix
of \((1^{k-t})\) in its lower-right corner. Its sign is \((-1)^t\).

Let \(\langle\cdot,\cdot\rangle\) be the Hall inner product with
orthonormal Schur functions. For \(p+q+r=n\),
\(\langle X_G,h_p h_q e_r\rangle\) counts disjoint ordered independent
sets of sizes \(p,q\) and an acyclic orientation on their residual
graph. To see the first two choices, specialize the alphabet to two
distinguished variables and a residual alphabet: extracting their
degrees \(p,q\) picks exactly these two color classes and leaves the
chromatic symmetric function of their complement. The Hall coproduct
identity identifies the remaining pairing with \(e_r\).
Inclusion-exclusion over edge sets \(F\) on the residual \(r\) vertices
expresses this function as a signed sum of the power sums indexed by
component sizes. Pairing the corresponding \(p_\mu\) with \(e_r\)
gives \((-1)^{r-\ell(\mu)}\), by the power sum expansion of \(e_r\).
Hence the final pairing is \((-1)^r\chi(-1)\), the number of acyclic
orientations \cite{stanley}. The empty residual graph contributes one.

Fix the union of the two ordered independent sets and the residual
orientation. The induced graph is bipartite and claw-free; every
degree is at most two. Its components are alternating paths and even
cycles. On the odd-order path components, including isolates, use the
odd-path word defined above. Even components contribute equal
numbers of vertices to the two sides, so the final surplus
\(\sur=\#1-\#2\) is the difference in their sizes.

For each \(t\), the positive term in \eqref{eq:jt} has side sizes
\(a,b+t\). If a word has a prefix with surplus below \(-t\), interchange
the sides in all odd components belonging to the first prefix attaining
\(-t-1\). The first side grows by \(t+1\), giving side sizes
\(a+t+1,b-1\), in the negative term (using commutativity of \(h_p h_q\)).
The reverse interchange is on the first prefix attaining \(t+1\),
which exists since the final surplus of the negative term is
\(a-b+t+2\). The residual orientation is unchanged, and the signs
cancel.

Thus the remaining contribution is described by a first independent
set \(A\) of size \(a\), a second independent set \(B\) of size \(b+t\),
and an acyclic orientation \(D\) of \(G[V\setminus A]\) for which
\(B\subseteq U\), the full set of sources. The orientation on the
original residual graph \(G[V\setminus(A\cup B)]\) extends uniquely
by directing all edges out of \(B\) in \(G[V\setminus A]\).
Conversely deleting \(B\) recovers that residual orientation.
The surviving signed sum is
\begin{equation}\label{eq:sum}
 \sum_{\substack{A\text{ independent},\,|A|=a\\D\in\D(G[V\setminus A])}}
 \ \sum_{\substack{B\subseteq U,\,|B|=b+t,\ 0\le t\le k\\
                     \text{every prefix surplus}\ge-t}}
   (-1)^t,
\end{equation}
where \(\D(H)\) is the set of acyclic orientations of \(H\).
We direct edges from earlier to later positions, the reverse of
the sink convention in \cite{bcc}.

\section{The full-source toggle}

We next prove invariance of the full selector and of the buffered
ballot condition. Fix \(A,D,U\), so \(G[A\cup U]\) is a fixed
bipartite union of paths and cycles. The individual candidate
test is still in \(H_v=G[A\cup B\cup\{v\}]\).

\begin{lemma}[Winner stability]\label{lem:toggle}
For nonempty \(U\), let \(s=s(A,B,U)\) be the full selector, for
any \(B\subseteq U\). Toggling membership of \(s\) in \(B\) preserves
both the winner and its priority.
\end{lemma}
\begin{proof}
Degrees of vertices of \(U\) in the fixed graph are just their
degrees into \(A\). A degree-zero candidate always has priority I;
a degree-two candidate always has priority III.
A degree-one candidate \(v\) has a potential partner \(u\) only
when its full path ends at another vertex \(u\in U\).
These pairs are disjoint. A pair is active if all internal vertices
of \(U\) along its full path are in \(B\); these internal vertices
have degree two. Without an active partner, the other end of the
component in \(H_v\) is an \(A\)-vertex, and \(v\) has priority II.
For an active pair \(v<u\), the priority table is
\[
\begin{array}{c|cccc}
 B\cap\{v,u\}&\varnothing&\{v\}&\{u\}&\{v,u\}\\ \hline
 v&\mathrm{II}&\mathrm{II}&\mathrm{I}&\mathrm{I}\\
 u&\mathrm{II}&\mathrm{III}&\mathrm{II}&\mathrm{III}.
\end{array}
\]
The larger end can never beat the smaller one.
If the winner has degree one, toggling it can affect only the
priority of its larger partner, which cannot outrank it in either
state. An isolated winner affects no tests. If a degree-two
vertex wins, every member of \(U\) must have degree two, because
each degree-one pair supplies a candidate of priority I or II
and an isolate has priority I. All candidates then stay at III.
\end{proof}

\begin{lemma}[Buffered ballot]\label{lem:ballot}
Let \(B_-=B\) with \(|B|=b+t\), and let
\(B_+=B_-\cup\{s\}\), where the full winner \(s\notin B_-\).
The condition that every odd-word prefix for \(B_-\) has surplus
at least \(-t\) holds if and only if the condition for \(B_+\)
holds with buffer \(t+1\).
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:toggle} the winner and priority are unchanged.
If the priority is I, then in \(G[A\cup B_+]\) the vertex \(s\)
is the smaller endpoint of an odd path with both endpoints in
\(B_+\), possibly an isolate. Removing \(s\) leaves an even path or
nothing. Thus the larger word contains one additional \(2\),
corresponding to that component. It is the first \(2\), since every
other smaller endpoint of an odd \(B_+\)-ended path is a priority-I
candidate and \(s\) is the minimum. Before that \(2\) the prefixes
contain only \(1\)'s; after deletion, the corresponding surpluses
increase by one. The two bounds are equivalent.

If the priority is II or III, neither word can contain a \(2\);
its component's smaller endpoint would be a priority-I candidate,
contradicting the winner's invariant priority. Both bounds hold.
\end{proof}

Toggle \(s\) in each summand of \eqref{eq:sum}, except when
\(t=0\) and \(s\in B\). No move can increase \(t\) above \(k\),
because then \(B\) already fills the complement of \(A\).
Lemmas~\ref{lem:toggle} and \ref{lem:ballot} give an involution with
opposite signs at non-fixed configurations. Its surviving
configurations are exactly those with \(|B|=b\), ordinary ballot,
and \(s(A,B,U)\in B\), each contributing \(+1\).

\section{Reading the surviving configurations}\label{sec:reading}

Direct all edges from \(A\) outward and keep \(D\) on its
complement. Assign each vertex the number of vertices in a longest
directed path ending there. Order \(A\) and \(B\) separately in
decreasing (length, label) order, and the tail in increasing order.
The resulting word respects every edge direction:
\(A\) and \(B\) are independent, \(B\) consists of sources outside
\(A\), and length strictly increases across directed edges within the
tail. The ranks computed from this word are exactly the assigned
lengths, and the three orders are forced. Reverse the first two
blocks to display the rows of the filling.

Conversely, orient all edges from earlier to later positions in a
corrected filling. Its row sets are independent, its second row
is a source subset in \(D\), and the rank-label conditions force
the three orders just described. Its source set is exactly the full
\(U\) used by the corrected test. The two procedures are inverse,
so the corrected fillings count the survivors of \eqref{eq:sum}.
Since the priority of each individual candidate depends only on
\(A,B,v\), restricting to \(U_0\) cannot displace a winner already
in \(B\subseteq U_0\). Every corrected filling is a printed one.
For \(k\le1\) the consecutive prefix and full source sets coincide.
This proves Theorem~\ref{thm:count}.

\subsection{Every shape with at least two singletons has an obstruction}

For \(a\ge b\ge2,k\ge2\), start from the six-vertex excess filling in
Section~\ref{sec:witness}. Add \(b-2\) disjoint edge components with
one end in each of \(A,B\); add \(a-b\) isolated \(A\)-vertices and
\(k-2\) isolated tail vertices. All new labels exceed \(6\).
This is still a claw-free incomparability graph of a \((3+1)\)-free
poset: append the two-element antichains and singleton blocks to
the original ordinal sum.

Read \(A,B\) in the forced CG orders and put the additional isolated
tail vertices in increasing order before \(1,2\).
The new tail isolates have rank one; \(1,2\) both have rank two.
The odd word is \(12\) followed by \(a-b\) ones, since each added
edge component is even. The printed independent prefix stops before
\(1\), and the printed winner is still \(4\).
The full source set also contains \(2\), which beats \(4\).
The filled shape therefore contributes to the printed count but not
to the corrected count. By Theorem~\ref{thm:count} the latter is
the Schur coefficient, also the \(P\)-tableau count by Gasharov's
theorem. This completes the proof of Theorem~\ref{thm:obstruction}.

\subsection{Natural labels repair the selector automatically}

Suppose now \(G=\Inc(P)\) with a natural labeling, and consider a
word satisfying the first three covering tests. If the full winner
\(v\) were outside \(U_0\), take \(w\) to be the first tail vertex
blocked from extending the consecutive independent prefix.
It has an earlier neighbor \(z\in U_0\). Vertex \(v\) occurs after
\(w\) and has earlier neighbors only in \(A\), so its rank is at
most two. The tail order implies
\[
 2\le r(w)\le r(v)\le2,\qquad w<v,\qquad r(z)=1.
\]
Then \(z\) has no neighbor in \(A\) and is isolated in its candidate
graph, giving priority I. In order to beat it, \(v\) must have
priority I and \(v<z\). As \(v\in U\) it is nonadjacent to both
\(w,z\) and hence comparable to each in \(P\).
Natural labels force \(w\ltp v\ltp z\), contradicting edge \(wz\).
Thus the full winner belongs to \(U_0\); the printed selector and
full selector agree.

\section{The one-exchange correspondence}

In this section \(G=\Inc(P)\), \(P\) is \((3+1)\)-free, and its
labeling is natural. Independent sets are chains. We prove three
facts that relate the corrected surviving configurations to
\(P\)-tableaux.

\subsection{Column conditions and ballot}

Let \(A,B\) be chains of lengths \(a,b+t\), with entries
\(A_i,B_j\) listed increasingly in \(P\).
\begin{lemma}[Shifted columns]\label{lem:columns}
The buffered ballot condition for the odd-path word is equivalent to
\begin{equation}\label{eq:column}
 B_{i+t}\nlp A_i\quad(1\le i\le b).
\end{equation}
\end{lemma}
\begin{proof}
Connected components of \(G[A\cup B]\) form totally ordered blocks
of \(P\): an outsider in this union is comparable to every element of
a different component and cannot lie strictly between adjacent
incomparable elements. Propagating along the edges in both
components gives a uniform direction of comparability. Natural
labels place those components in their \(P\)-order.

Let \(\alpha,\beta\) count the already processed \(A,B\) entries
at a component boundary. The ballot condition is
\(\beta\le\alpha+t\) at each such boundary, since even components
contribute zero surplus and odd components contribute their
word letter. A violation puts \(B_{\alpha+t+1}\ltp A_{\alpha+1}\)
where \(\alpha+1\le b\), violating \eqref{eq:column}.

Conversely assume the boundary inequalities. Fix \(i\le b\) and
\(y=B_{i+t}\), and let \(\alpha,\beta\) count the entries before
its component. Put \(r=i+t-\beta\), its index in the \(B\)-side of
that component. If \(i\le\alpha\), then \(A_i\ltp y\).
Otherwise the preceding boundary implies \(i-\alpha\le r\).
The first \(r\) vertices of that component's \(B\)-side have
at least \(r\) distinct \(A\)-neighbors with one possible exception:
\begin{itemize}
\item An even path or cycle, or a path with both ends in \(A\),
admits a matching covering the entire \(B\)-side, by alternating edges.
\item On an odd path with both ends in \(B\), any specified \(B\)
vertex may be omitted from such a matching by using alternating
edges on the two even subpaths. Thus only the entire \(B\)-side can
fall short, by one (including an isolated \(B\)-vertex).
In this case the following boundary inequality gives
\(\beta+r\le\alpha+r-1+t\), hence \(i-\alpha\le r-1\).
\end{itemize}
So the first \(r\) vertices have at least \(i-\alpha\) distinct
\(A\)-neighbors in every case. None can be strictly greater than \(y\)
in \(P\), because it is incomparable to a \(B\)-entry at most \(y\).
There are also \(\alpha\) preceding \(A\)-entries smaller than \(y\).
As \(A\) is a chain, \(A_i\) cannot be strictly greater than \(y\).
\end{proof}

\subsection{The tail and least source}

\begin{lemma}\label{lem:tail}
In an acyclic orientation of an incomparability graph, there is a
unique forward vertex order with no adjacent \(P\)-descent. It is
obtained by repeatedly removing the least source in \(P\).
\end{lemma}
\begin{proof}
Sources form a chain, so the least source exists uniquely.
After removing it, the next chosen source either was previously
available, in which case it is larger, or has become available
because of a directed edge from the removed vertex, in which case
it is incomparable with that vertex. Thus there is no adjacent
\(P\)-descent.

Conversely, in any forward order in which the least source \(u\)
does not come first, the first source is larger than \(u\).
Every earlier vertex before \(u\) is comparable with \(u\), since
no edge points into \(u\). A transition from above \(u\) to below
\(u\), or the step from a vertex above \(u\) to \(u\) itself, is a
\(P\)-descent. Hence \(u\) must be first; repeat inductively.
\end{proof}

Read \(A,B\) as row sets, and let \(D\) be the orientation on
\(V\setminus A\) obtained by placing \(B\) before the tail.
Let \(U\) be the sources of \(D\) and \(m\) the least source in \(P\)
(equivalently its smallest numeric label).
For a tableau, Lemma~\ref{lem:tail} forces the tail to be the
least-source reading in \(D-B\); its first entry (if any) must not
be smaller in \(P\) than the first \(B\)-entry.
This condition is equivalent to \(m\in B\).
If the first tail vertex were smaller, it would precede all of
the chain \(B\) in \(P\) and be a smaller source of \(D\).
Conversely, if \(m\notin B\), it remains available after removing \(B\);
the first tail entry is at most \(m\) in \(P\), strictly smaller than
every member of \(B\). For an empty tail \(m\in B\) automatically.

\subsection{Least-source stability}

\begin{lemma}\label{lem:least}
Toggling the membership in \(B\) of the least source \(m\) preserves
the full selector \(s(A,B,U)\).
\end{lemma}
\begin{proof}
If \(m\) has degree zero in \(G[A\cup U]\), it is the winner.
If its degree is one, the active-pair table of Lemma~\ref{lem:toggle}
shows that only its possible larger partner's priority can change;
that partner can never beat \(m\).
If \(m\) has degree two, list its two \(A\)-neighbors as
\(c\ltp d\). If \(c\) has another neighbor \(u\) in \(U\),
then \(m\ltp u\), since \(m\) is the least source.
Neither \(d\ltp u\) nor \(u\ltp d\) is possible, since these would
give \(c\ltp u\) or \(m\ltp d\), respectively, contradicting the
known edges. Thus \(u,d\) are adjacent and the degree bound forces
an isolated four-cycle. Otherwise \(c\) is a leaf.
In neither case can \(m\) be internal to a full path joining two
degree-one sources. Toggling \(m\) therefore leaves all active-pair
statuses unchanged, and leaves the winner unchanged.
\end{proof}

\subsection{The algorithms and their inversion}

The following procedures keep the first row set \(A\) and the
orientation \(D\) fixed. They use the same \(U,m\) and compute
\(s=s(A,B,U)\) for the input.

\paragraph{Forward (tableau to covering).}
If \(s\notin B\), replace \(m\) by \(s\) in \(B\); otherwise keep
\(B\). With the resulting \(B\), use the CG reading orders of
Section~\ref{sec:reading} (and reverse the first two blocks for display).

\paragraph{Inverse (covering to tableau).}
If \(m\notin B\), replace \(s\) by \(m\) in \(B\); otherwise keep
\(B\). Display \(A,B\) increasingly in \(P\) and form the singleton
tail by repeated least-source removal from \(D-B\).

For a tableau the conditions on \(A,B,D\) are precisely the row
chains, ballot at level zero (Lemma~\ref{lem:columns}), and
\(m\in B\), with the tail reading in Lemma~\ref{lem:tail}.
For a covering the corresponding conditions are row chains,
level-zero ballot and \(s\in B\), with the CG reading, since the
printed and full selectors agree.

To justify a genuine forward exchange, first adjoin \(s\) to the
tableau's \(B\), preserving ballot with buffer one by
Lemma~\ref{lem:ballot}. Then remove \(m\), the first member of the
enlarged chain. The shifted columns in \eqref{eq:column} become
exactly the ordinary columns, so the buffer returns to zero.
In the inverse exchange, first adjoin \(m\), preserving ballot with
buffer one by the shifted columns, and then remove \(s\), by
Lemma~\ref{lem:ballot}. Both intermediate operations preserve the
selector by Lemmas~\ref{lem:toggle} and \ref{lem:least}.
All exchanged vertices remain sources in the same \(D\), so \(U,m\)
are fixed when the new filling is read. Each genuine exchange leaves
the other required anchor absent and is undone by the opposite
exchange. If no exchange occurs, both anchors lie in \(B\); the
respective canonical readings are unique. This proves mutual
inversion. For \(k=0\), no exchange is needed.

For illustration, relabel the witness poset by sending
\((1,2,3,4,5,6)\) to \((5,1,4,6,2,3)\).
Its incomparability edges become \(12,23,56\), with a natural
labeling. Tableau \(13/25/4/6\) has
\(U=\{2,4,5\}\), \(m=2\), \(s=4\).
The forward map gives \(13/45/2/6\); the inverse restores \(2\).

Given adjacency and order matrices, orienting edges, obtaining ranks
and sources, and sorting require at most quadratic time apart from
any sorting cost. At most \(n\) candidate tests each inspect an
induced graph of at most \(n\) vertices in \(O(n^2)\) time.
Repeated least-source extraction also takes at most \(O(n^3)\)
time with naive recomputation. Thus the algorithms use
\(O(n^3)\) time and \(O(n^2)\) space, without enumerating either
object set. This completes Theorem~\ref{thm:map}.

\section{Computational checks and scope}

The six-vertex example admits direct hand verification and the
following separate computational checks. Two implementations
enumerate independent row sets or literal words, and independently
extract Schur coefficients using proper-coloring alternants or
edge-subset inclusion-exclusion. In the six-vertex census,
\(15{,}272\) of the \(32{,}768\) labeled simple graphs are claw-free.
At shape \((2,2,1,1)\) the printed count agrees with the coefficient
in \(15{,}194\) cases, exceeds it by one in \(72\) cases, and by two
in \(6\) cases. The corrected count agrees throughout.
Thus there are \(78\) affected labeled graphs and \(84\) extra
fillings. These are finite checks, not a substitute for the
arbitrary-order cancellation proof.

The independently generated linear-extension labeled orders of at
most seven elements avoiding \((3+1)\) were tested on both object
sets for the claimed shapes. For \(b\ge2\) there were \(2{,}136{,}953\)
objects on each side over the combined finite range, with \(74{,}731\)
genuine exchanges per side; the two predicates, image membership,
invariance of the orientation and anchors, and both round trips
were checked. The original implementation additionally tested a
larger-order sample of six graph types in six shapes, comprising
\(3{,}252\) objects on each side. That larger sample is not an
exhaustive census.

For the original six-vertex witness, Lean 4.19.0 evaluates the
enumeration size \(720\), the tableau count \(20\), the printed
count \(21\), the repaired count \(20\), and the unique extra
filling \(354612\) relative to the repaired count.
The five theorem axiom reports are empty. This checks five
finite evaluations, not the definitions' equivalence to the source
paper or the general proofs. The latter are the mathematical
arguments above.

The finite enumerations and Lean evaluations described above are computational checks; the source package for this manuscript does not include the enumeration programs or Lean files.

The result concerns the definitions in the cited version~1.
It repairs a specific Schur coefficient count, not a general
Schur-positivity theorem or the \(e\)-positivity conjecture for
claw-free and net-free graphs. The constructive theorem is limited
to natural labelings and the stated shapes.

\section*{Use of AI tools}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. OpenAI's GPT was used to develop the labeled counterexample, the corrected selector, the inverse maps and the finite enumerations. Separate AI-assisted reviewers checked the mathematical arguments and reproduced the counts. AI tools assisted with the finite Lean evaluations and manuscript preparation.

\section*{Lean companion}
A scoped Lean 4 companion contains 18 named theorem statements. The buffered-ballot and selector identities and conditional signed-survivor cancellation are covered; the graph-to-selector correspondence, Schur counting, and inverse maps are not formalized. The exact public \href{https://github.com/ZackaryLoevseth/q153-schur-selector-lean/tree/df9b87931bd607e75363a1e95b8e2312a574584c}{Lean source} and \href{https://github.com/ZackaryLoevseth/q153-schur-selector-lean/actions/runs/52151706101}{independent mechanical preflight run} are available. This companion verifies only its stated Lean components, not the entire manuscript.

\end{document}